\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.64\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Cutting Quantum Spheres and Large Deviations for Marked Liouville Disks},
  pdfauthor={Da Wu},pdfsubject={Large deviations for a free boundary Liouville field and its area and length measures},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\toS}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\D}{\mathbb D}\newcommand{\T}{\mathbb T}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\SC}{{\widehat{\C}}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\IL}{I^{\mathrm L}}\newcommand{\ep}{\varepsilon}
\newcommand{\lp}{\Lambda_\partial}\newcommand{\m}{m_\partial}
\newcommand{\Z}{\mathcal Z}
\newcommand{\F}{\mathcal F}

\newcommand{\J}{\mathcal J}
\newcommand{\V}{\mathcal V}\newcommand{\M}{\mathcal M_+}
\newcommand{\Qs}{\mathrm{QS}}\newcommand{\Qd}{\mathrm{QD}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\ftlink}{\href{https://hexagonmath.org/2612.06959v3}{Hexagon 2612.06959v3}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}

\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}
\title[Cutting Quantum Spheres and Marked Liouville Disks]{Cutting Quantum Spheres and Large
Deviations\\for Marked Liouville Disks}
\author{Da Wu}
\date{28 December 2026}
\keywords{Liouville quantum gravity, quantum disk, large deviations, Gaussian multiplicative
chaos, conformal welding, Schramm--Loewner evolution}
\begin{document}
\begin{abstract}
We prove a joint large deviation principle for the field, area measure and
boundary length measure of a Liouville disk with free boundary conditions
and heavy insertions. The speed is $\gamma^{-2}$ and the perimeter is free
to vary. We then cut an unmarked quantum sphere along an independent
$\mathrm{SLE}_{\gamma^2}$ loop. On one disk we use three independent
boundary length samples to fix a chart and prescribe the insertions there.
Integrating out the second disk weights the first by
$\ell^{-4/\gamma^2-4}$ at perimeter $\ell$, up to a constant.
At fixed perimeter this factor cancels. At fluctuating perimeter it adds
$4\log\ell$ to the action and raises the limiting total charge threshold
from two to four. Its reciprocal recovers the marked disk law.
For two retained disks the rate is the sum of their actions, centered
under the constraint of equal perimeters. We also prove a cutting identity
for the finite parts of the classical actions when the conical singularities
lie off a loop of finite Loewner energy.
\end{abstract}
\maketitle
\begin{center}
\small\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{.91\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{literature}{Relation to Prior Work}
\contentsrow{disintegrate}{Disintegration of the Cut Measure}
\contentsrow{gauss}{A Joint Gaussian Large Deviation Principle}
\contentsrow{moments}{Small Masses and Negative Moments}
\contentsrow{integrate}{Integration Over the Common Perimeter}
\contentsrow{consequences}{Perimeter Densities and Linear Sources}
\contentsrow{classicalsec}{Cutting a Classical Field With Conical Singularities}
\contentsrow{limits}{What the Cut Determines}
&\hyperref[sec:references]{References}&\pageref{sec:references}\\
\bottomrule
\end{tabular*}
\end{center}

\section{Introduction and Main Results}\label{intro}
Cut a quantum sphere along a simple loop and choose one of the two disks.
Suppose we know the law of that disk at every fixed perimeter. What law
do we obtain if we forget the perimeter as well as the other disk?

The answer depends on the mass of the disk that we discard. At length
$\ell$, the disk on the other side of the loop has to supply a boundary
of exactly that length. The welding identity of Ang, Holden and Sun
\cite[Theorem~1.1]{ahs} makes this dependence explicit. A further power
of $\ell$ enters when we choose three points to fix disk coordinates.
We compute both powers before taking the semiclassical limit.

The distinction is already visible for three interior insertions of order
one. The marked disk has finite mass for small $\gamma$, whereas the same
insertions on one side of the cut give infinite mass at small perimeter.
Theorems~\ref{tar}--\ref{two} give the two laws and the exact correction
relating them.

\Needspace{9\baselineskip}
\subsection{The Disk With Prescribed Charges}\label{law}
Let $\D$ be the unit disk, $\T=\partial\D$, and use Euclidean area $\dd A$ and arclength $\dd s$.
Fix finitely many distinct $z_i\in\D$ and distinct $s_j\in\T$. Throughout, unless specified
otherwise,
\begin{equation}\label{regime}
 0<\chi_i,b_j<2,\qquad
 \sigma=\sum_i\chi_i+\tfrac12\sum_j b_j>2,\qquad
 \delta=\sigma-2,\qquad \Lambda>0,\quad\lp\ge0 .
\end{equation}
Either list may be empty. Set $\ep=\gamma^2$ and $Q=2/\gamma+\gamma/2$. In the convention of
Huang, Rhodes and Vargas \cite[Theorem~3.1 and Proposition~3.2]{hrv}, the insertions are
$\chi_i/\gamma,b_j/\gamma$ and the cosmological constants are $\Lambda/\ep,\lp/\ep$. The total
charge condition at fixed $\gamma$ is $\sigma>2+\ep/2$. We take $\gamma$ sufficiently small
throughout.

Write $X$ for the Neumann Gaussian free field (GFF) with boundary mean zero. Its covariance and
the scaled background are
\begin{equation}\label{G}
 G(z,w)=-\log|z-w|-\log|1-z\bar w|,\quad
 S=\sum_i\chi_iG(\cdot,z_i)+\tfrac12\sum_j b_jG(\cdot,s_j).
\end{equation}
Use the flat Gaussian multiplicative chaos (GMC) measures $M_\gamma,N_\gamma$ of $X$, with
respective regularized densities $r^{\ep/2}e^{\gamma X_r}$ and $r^{\ep/4}e^{\gamma X_r/2}$ as in
\cite[Propositions~2.1--2.2]{hrv}. We take the same Euclidean circle and boundary arc conventions
for the quantum disks in \cite[\S2.1]{ahs}. In particular a deterministic rescaling of boundary
chaos, if used, must be made on both sides and in the length variable of the disintegration. For
a real constant $t$ define the random triple
\begin{equation}\label{triple}
 Y=S+\gamma X+t,\qquad \mu=e^{S+t}M_\gamma,\qquad
 \nu=e^{(S+t)/2}N_\gamma .
\end{equation}
Write $A=\mu(\overline\D)$ and $\ell=\nu(\T)$, extending area by zero on $\T$. We normalize the measure
\begin{equation}\label{disk}
 \exp\!\left\{\frac{(\delta-\ep/2)t-\Lambda A-\lp\ell}{\ep}\right\}
 \dd t\,\PP_X(\mathrm dX)
\end{equation}
by its mass $Z_\gamma$. This convention keeps $t=\gamma c$ and omits all field-independent
insertion constants. Equation~\eqref{disk} also defines the law for $\lp=0$.

Use the norm on $E=(H^1(\D))^*$ and weak convergence of finite positive measures on the indicated
compact spaces. Put
\[
 \mathcal X=E\times\M(\overline\D)\times\M(\T),\qquad
 D(h)=\frac1{4\pi}\int_\D|\nabla h|^2\dd A,\qquad
 \m h=\frac1{2\pi}\int_\T\Tr h\dd s .
\]
For $h\in H^1(\D)$ let
\begin{align}
 T_S(h)&=(S+h,\ e^{S+h}\dd A,\ e^{(S+\Tr h)/2}\dd s),\label{graph}\\
 A_S(h)&=\int_\D e^{S+h}\dd A,\qquad
 L_S(h)=\int_\T e^{(S+\Tr h)/2}\dd s,\nonumber\\
 \F(h)&=D(h)-\delta\m h+\Lambda A_S(h)+\lp L_S(h).\label{F}
\end{align}
We use the boundary values of $S$ off the marks in these integrals. Write $[J]=J-\inf J$ on the
indicated domain. A good large deviation
principle (LDP) at speed $\ep^{-1}$ for laws $P_\gamma$ means that the rate
$I$ has compact sublevel sets and, for open $O$ and closed $K$,
\[
 \liminf_{\gamma\downarrow0}\ep\log P_\gamma(O)\ge-\inf_O I,\qquad
 \limsup_{\gamma\downarrow0}\ep\log P_\gamma(K)\le-\inf_K I .
\]

\begin{theorem}[Marked Disk at Fluctuating Perimeter]\label{tar}
Under \eqref{regime}, $0<Z_\gamma<\infty$ for small $\gamma$ and $\lim_{\gamma\downarrow0}\ep\log
Z_\gamma=-\min\F$. The normalized triple \eqref{triple} satisfies a good large deviation
principle on $\mathcal X$ with speed $\ep^{-1}$ and rate
\begin{equation}\label{rate}
 I(T_S(h))=[\F](h),\quad h\in H^1(\D),\qquad I=+\infty\ \text{off this graph}.
\end{equation}
There is a unique minimizer. The field alone has the same rate at $S+h$ and infinite rate elsewhere.
\end{theorem}

\lead{Proof of Theorem~\ref{tar} in outline.}
First fix the additive constant. Smoothing the Gaussian field makes both
approximating measures continuous functions of the field. By
Lemma~\ref{approx}, the probability that either approximation misses
a fixed tolerance has arbitrarily high exponential cost as the smoothing
radius decreases. This includes the neighborhoods of the marks.
Proposition~\ref{shape} therefore puts the finite rate on the graph of
the two exponentials. To integrate the constant we need inverse moments
of order $\ep^{-1}$. Lemmas~\ref{tangent} and~\ref{neg} obtain them by
testing the mass on a single patch away from the marks.
Proposition~\ref{pressure} controls both tails of the integral and gives
the normalizing constant.

\lead{The perimeter density.}
Let $p_\gamma(l)$ be the density of the perimeter under the normalized
law \eqref{disk}. Corollary~\ref{profile} gives, locally uniformly for $l>0$,
\begin{equation}\label{introprofile}
 \lim_{\gamma\downarrow0}\ep\log p_\gamma(l)
       =\min_h\F(h)-\min_{L_S(h)=l}\F(h).
\end{equation}
In particular the area penalty affects the leading cost of an atypical
perimeter. The same argument gives the conditional LDP when the prescribed
length varies with $\gamma$ and tends to $l>0$.

\subsection{Cutting the Sphere}\label{geolaw}
Let $\Qs$ denote the unmarked quantum sphere measure and let
$\mathrm{SLE}^{\rm loop}_{\gamma^2}$ denote the unrooted Schramm--Loewner
evolution loop measure. We start with the product
$\Qs\otimes\mathrm{SLE}^{\rm loop}_{\gamma^2}$ on curve-decorated quantum
surfaces modulo conformal changes of coordinates \cite[\S1]{ahs}.
Both factors are infinite. We label the two sides by a fair coin, cut along
the loop, and retain either side 1 or both sides. The common quantum perimeter is $\ell$. We
write $l$ for a specified value of $\ell$. Every weight below is applied before normalization.

Given the surfaces, take three independent samples from the normalized boundary length of each
retained disk, independently across disks. Starting from the first point, order the other two
counterclockwise. Send the triple to prescribed cyclically ordered $r_1,r_2,r_3\in\T$ disjoint
from the $s_j$. In each such chart write $Y$ for $\gamma$ times the embedded quantum field and
$A$ for its area. Thus the chart change for $Y$ under a conformal map $f$ is $Y\circ f+\gamma
Q\log|f'|$.

We now define the weight that inserts the prescribed charges in the cut chart. Fix a nonnegative
$C^\infty_c(\D)$ probability density. Denote by $P_{\rho,w}$ its translate and rescaling to
radius $\rho$ about $w$ for an interior mark, and about $(1-2\rho)w$ for a boundary mark. For
small enough $\rho>0$ all supports are disjoint and inside $\D$. With $G\tau=\int
G(\cdot,z)\tau(z)\dd A(z)$, set
\begin{align}
 S^0_\gamma&=\frac{\ep}{2}\sum_{k=1}^3G(\cdot,r_k),\qquad
 \tau=\sum_i\chi_i P_{\rho,z_i}+\tfrac12\sum_j b_jP_{\rho,s_j}
             -\tfrac\ep2\sum_{k=1}^3P_{\rho,r_k},\label{tau}\\
 W_{\gamma,\rho}(Y)&=
 \exp\!\left\{\frac{\pair{Y-S^0_\gamma}{\tau}
               -\frac12\pair{G\tau}{\tau}-\Lambda A-\lp\ell}{\ep}\right\}.
 \label{W}
\end{align}
The three negative terms in $\tau$ cancel the chart insertions as
$\rho\downarrow0$. The two deterministic subtractions in the exponential
normalize the Gaussian translation. The prescribed charges are fixed in
these coordinates, so the weighted law generally couples the sphere and the loop.

Write $m_\gamma(\ell)=c_\gamma\ell^{-4/\ep-2}$ for the mass of the unmarked quantum disk
disintegrated against $\dd\ell$ \cite[Lemma~2.4]{ahs}. Call
\begin{equation}\label{compensator}
 C_\gamma(\ell)=\frac{\ell^2}{m_\gamma(\ell)}
\end{equation}
the perimeter compensation. Its scalar normalization will play no role.

\Needspace{8\baselineskip}
\begin{theorem}[One Side of the Cut]\label{one}
Keep side 1 and apply \eqref{W}. For all sufficiently small $\gamma$ and all sufficiently small
$\rho$ we obtain the following laws.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item With the additional factor $C_\gamma(\ell)$, the law of the triple after normalization is exactly \eqref{triple}--\eqref{disk} with $S$ replaced by
 \begin{equation}\label{Srho}
 S_{\gamma,\rho}=S^0_\gamma+G\tau
 \end{equation}
 and the same $\delta$. As $\rho\downarrow0$ it converges weakly to the marked disk of Theorem~\ref{tar}.
 \item Without $C_\gamma(\ell)$, the measure on this triple is proportional to the one in \textup{(i)} times $\ell^{-4/\ep-4}$. Its mass is infinite if $\sigma\le4+5\ep/2$. For fixed $\sigma>4$ and small enough $\gamma$ it is finite, and its normalized limit as $\rho\downarrow0$ has this same additional density relative to the marked disk, up to normalization.
\end{enumerate}
For both finite regimes the limiting laws, and also the laws for every choice
$\rho=\rho(\gamma)\downarrow0$, satisfy good LDPs on $\mathcal X$ at speed $\ep^{-1}$. On
\eqref{graph} their respective rates are
\begin{equation}\label{ratesone}
 [\F](h),\qquad [\F+4\log L_S](h).
\end{equation}
They are infinite off the graph.
\end{theorem}

\lead{Proof of Theorem~\ref{one} in outline.}
The welding measure contributes $\ell\,\mathrm d\ell$.
Forgetting side 2 contributes $m_\gamma(\ell)$, while sampling the
three coordinate marks from a probability measure divides the triply
marked law by $\ell^3$. Lemma~\ref{cutlaw} identifies that law in the
disk chart. Lemma~\ref{shift} implements \eqref{W} by Gaussian translation
at fixed perimeter. This translation changes the field and the additive
constant together. Proposition~\ref{disprop} then leaves precisely
$\ell m_\gamma(\ell)/\ell^3$. Lemma~\ref{bg} and Proposition~\ref{pressure}
allow the insertion cutoff to tend to zero at any rate.

\lead{The threshold at four.}
At a fixed field shape the exponent in the integral over
$t$ is $(\sigma-4-5\ep/2)t/\ep+O(1)$ as $t\to-\infty$. Thus three
interior orders equal to one give a divergent integral. For five such
orders both laws exist. Adding $c$ to $h$ changes their rate difference
by $2c$. At fixed length the normalized kernels coincide
(Corollary~\ref{profile}).

\begin{theorem}[Two Sides at a Common Perimeter]\label{two}
Keep both disks. Choose data satisfying \eqref{regime} on each side, using a subscript $i=1,2$
for its data. Multiply by $W^{(1)}_{\gamma,\rho}W^{(2)}_{\gamma,\rho}$ without any perimeter
compensation. The measure is finite and nonzero for small $\gamma$. At fixed such $\gamma$ the
normalized pair of triples has a weak limit as $\rho\downarrow0$. For this limit, or along any
$\rho(\gamma)\downarrow0$, the pair satisfies a good LDP on $\mathcal X^2$ at speed $\ep^{-1}$.
The rate on the pairs $(T_{S_1}(h_1),T_{S_2}(h_2))$ is
\begin{equation}\label{joint}
 \F_1(h_1)+\F_2(h_2)-
 \min_{L_{S_1}(v_1)=L_{S_2}(v_2)}\{\F_1(v_1)+\F_2(v_2)\}
 \quad\text{if }\ L_{S_1}(h_1)=L_{S_2}(h_2).
\end{equation}
It is infinite otherwise. One may retain the uniform relative phase of the two boundaries at zero additional cost.
\end{theorem}

\Needspace{6\baselineskip}
\lead{Proof of Theorem~\ref{two} in outline.}
Keep the two kernels of Lemma~\ref{shift} at a common length and write
$u=2\log\ell$. The remaining factor in the integral against $\dd u$ is
proportional to $\ell^{-6}$ (Proposition~\ref{disprop}). For fixed $u$
it contributes zero at speed $\ep^{-1}$. Proposition~\ref{pressure} justifies
the same conclusion after integration over the two unbounded tails.
Corollary~\ref{weldmap} recovers the boundary identification from the
length measures and the relative phase.

\lead{A common perimeter.}
When the two sets of data agree, the cost of a prescribed length $l$ is
$2(\min_{L_S(h)=l}\F(h)-\min_h\F(h))$, twice the cost for a single disk.
In general one minimizes the sum of the two
uncentered costs over one length. To charge the seam only once, split
its coefficient between the two disks.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\draw[ink,thick] (0,0) circle (.99);
\draw[sea,thick,dashed] (-.99,0) arc (180:0:.99 and .28);
\draw[sea,very thick] (-.99,0) arc (180:360:.99 and .28);
\node at (0,.54) {$1$}; \node at (0,-.60) {$2$};
\draw[->,steel,thick] (1.2,0)--(2.6,0) node[midway,above]{cut};
\foreach \a/\i in {3.62/1,5.60/2}{
 \draw[sea,thick] (\a,0) circle (.80);
 \node at (\a,0) {$\ell$};
 \foreach \t in {90,210,330}{\fill[ink] (\a,0)++(\t:.8) circle (1.6pt);}
}
\draw[->,steel,thick] (6.61,.12)--(7.33,.68);
\draw[->,steel,thick] (6.61,-.12)--(7.33,-.68);
\node[anchor=west,align=left] at (7.39,.72) {Keep one disk\\$m_\gamma(\ell)/\ell^2$};
\node[anchor=west,align=left] at (7.39,-.72) {Keep both disks\\$\ell^{-6}$ at $u=2\log\ell$};
\end{tikzpicture}
\caption{The three dots fix the disk chart. The factors on the right multiply the integrals in
the common variable $u=2\log\ell$, up to constants. Only the one-disk factor has an exponent of
order $1/\ep$.}
\label{figcut}
\end{figure}

\subsection{A Classical Cutting Identity}
Theorem~\ref{classical} gives a deterministic counterpart of the cut.
Let $\eta$ be a bounded Jordan loop of finite Loewner energy $\IL(\eta)$.
Let $Y$ be a planar log-area density with finitely many poles
$\chi_j\log(1/|z-p_j|)$, $0<\chi_j<2$, off $\eta$ and with term
$-4\log|z|$ at infinity. After subtraction of these local models, assume
that the remainder belongs to $H^1$ on the sphere. For the Riemann maps
$f,g$ from the disk and the exterior disk, with $g(\infty)=\infty$, put
$U=Y\circ f+2\log|f'|$ and $V=Y\circ g+2\log|g'|$. Denote by $d_j$ the
modulus of the corresponding derivative at the preimage of $p_j$.
With the circle means and curvature terms of
\eqref{finitepart}--\eqref{actions}, the identity reads
\begin{equation}\label{preview}
 \mathcal S_{\D}(U)+\mathcal S_{\D^*}(V)-\mathcal S_{\C}(Y)
     =\IL(\eta)+\sum_j(\chi_j^2/2-2\chi_j)\log d_j.
\end{equation}

\lead{Proof in outline.}
We truncate the poles and the logarithm at infinity before applying
Viklund and Wang's cutting theorem \cite[Theorem~3.6]{vw}. Transporting
the deleted circles changes the counterterms by
$(\chi_j^2/2)\log d_j$ and the insertion averages contribute
$-2\chi_j\log d_j$. The exterior terms at infinity cancel.
Subtracting the singular parts first permits approximation in $H^1$.

\lead{Which marks are prescribed.}
Even a dilation at a single pole detects the quadratic term in
\eqref{preview} (Example~\ref{dilation}). An ambient pole off the loop
has an interior preimage on exactly one disk. The boundary
charges of Theorems~\ref{one} and~\ref{two} enter through \eqref{tau}
in the cut charts. The LDP for an independent sphere with fixed ambient
heavy marks and a rooted loop is a separate problem. Section~\ref{limits}
explains why continuity of restriction in the chosen norm cannot be
assumed.

\section{Relation to Prior Work}\label{literature}

\subsection{Semiclassical Fields}
Huang, Rhodes and Vargas \cite{hrv} constructed the disk theory used in \eqref{disk}. Lacoin,
Rhodes and Vargas proved field LDPs in the Dirichlet disk model \cite[Theorems~3.4 and 4.2]{lrvD}
and on the sphere with heavy insertions \cite[Proposition~2.5]{lrvS}. The Dirichlet problem fixes
the boundary. The spherical regime has fixed ambient marks, individual orders below two and total
order above four. In the product used here the sphere is unmarked. The coincidence of the number
four in Theorem~\ref{one}(ii) follows from perimeter integration.

Cercl\'e \cite[Theorems~1.1, 2.5 and 4.7, Corollary~4.8]{cer} treats the classical boundary value
problem, the partition function and fluctuations. Comparing the coefficients of the uncentered
classical actions in the flat gauge gives the following dictionary. A superscript $\mathrm C$
refers to \cite{cer}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Here & Convention of \cite{cer}\\
\midrule
Orders & $\chi_i,b_j$ & $a_i^{\mathrm C}=-\chi_i/2,\ b_j^{\mathrm C}=-b_j/2$\\
Singular Euler characteristic & $1-\sigma/2$ & $\chi(\D,D_{\mathbf z,\mathbf a})$\\
Area coefficient & $\Lambda$ & $\Lambda^{\mathrm C}/(2\pi)$\\
Length coefficient & $\lp$ & $2\sigma^{\mathrm C}/\pi$\\
\bottomrule
\end{tabular}
\end{center}
In particular $-2(1-\sigma/2+\ep/4)=\delta-\ep/2$. A change from boundary mean to area mean also
changes the constant coordinate. Fluctuations against fixed bounded tests alone do not determine
the exponential costs of excursions. For example, a modification with probability $e^{-c/\ep}$
leaves such a limit unchanged while putting cost at most $c$ on any neighborhood to which it
moves the field. Our proof retains both measures at the deviation scale.

\subsection{Quantum Disks and Their Weldings}
The finite-$\gamma$ geometric inputs are the welding and disintegration of Ang, Holden and Sun
\cite{ahs,disks} and the triply marked embedding of Cercl\'e \cite[Corollary~1.2]{unitlaw}. In
particular the perimeter powers in Figure~\ref{figcut} follow from these identifications. The
limit analysis is needed because the insertions, the opposite side and the cosmological terms all
change weights at speed $\gamma^{-2}$.

Fan and Tu \cite[\S3, especially Lemmas~3.11--3.15]{unit} use the Mehler operator to control GMC
approximations and prove a joint Gaussian LDP on the way to a unit-area disk limit. We adapt that
argument to the Neumann kernel and the singular bulk and boundary densities on a compact disk.
Related work of the same authors concerns one fixed arc and quantum wedges \cite{left,wedge}.
Their subsequent preprint \cite[Theorems~1--3]{ft} treats the weight-two disk at total perimeter
one, localized stability of welding, and the annular restriction of the SLE loop measure. In
their first theorem the chart uses one typical point and two successive thirds of boundary
length. For arcs $J_k$ between the cube roots of unity the finite-rate fields obey
\[
 \int_{J_k}e^{\Tr\psi/2}\dd s=\tfrac13,\qquad
 I_{\D}(\psi)=D(\psi)+2\m\psi+4\log(2\pi).
\]
Their topology includes local negative Sobolev convergence and weak convergence of the measures.
In this law a tilt by $e^{-(\Lambda A+\lp)/\ep}$ simply adds $\Lambda A$ to the rate before
recentering, by the bounded-above exponential tilt lemma. The constraints remain. In
\eqref{disk}, the three arc masses can vary and $S$ can have logarithmic poles.

Hughes \cite[Theorems~1.2--1.4 and 5.1]{hughes} studies circle chaos and its normalized welding.
He obtains a H\"older topology for cumulative functions and a uniform topology for interfaces.
For unparametrized traces the rate includes twice the electrical thickness. Fan and Tu \cite{ft}
obtain pure loop Loewner energy for the whole-sphere measure restricted to loops in a fixed
closed annulus separating its complementary caps, with spherical Hausdorff convergence. These
loop results have different normalizations. For further relations between loop measures, quantum
disks and electrical thickness see Ang, Cai, Sun and Wu \cite[\S\S1 and 7]{acsw}. We use no loop
LDP as an input.

The deterministic result builds on the Loewner energy formula of Wang \cite{wang} and the cutting
identity of Viklund and Wang \cite[Theorem~3.6]{vw}. The disk--sphere action balance in \cite{ft}
concerns regular fields rescaled to unit area. We keep off-seam singularities, specify the finite
parts on both sides, and check the normalization at infinity. The question addressed here is how
integrating out a disk changes the cost of a fluctuating perimeter when the retained insertions
are prescribed in the cut charts.

\lead{Organization.} Section~\ref{disintegrate} identifies the measures before taking any limit.
Sections~\ref{gauss} and~\ref{moments} treat Gaussian approximations and small masses.
Section~\ref{integrate} proves the three LDPs using the same integral.
Sections~\ref{consequences}--\ref{limits} give consequences, the classical identity and limits of
the method.

\section{Disintegration of the Cut Measure}\label{disintegrate}

\subsection{The Unmarked Surfaces and a Choice of Coordinates}
Write $\doteq$ for equality up to a positive finite scalar depending only on the parameters,
never on the integration variables. We use the unmarked measure $\Qd$ of
\cite[Definition~2.3]{ahs}. Thus one forgets the two ends of the weight-two disk after
multiplication by inverse squared perimeter. Conditionally on the underlying surface these ends
were independent normalized length samples \cite[Proposition~2.2]{ahs}. Write
$\Qd=\int_0^\infty\Qd(l)\dd l$.

\begin{lemma}[Measure Before Inserting Charges]\label{cutlaw}
After labeling and cutting, the two surfaces and their boundary identification have law
\begin{equation}\label{ahs}
 \doteq\ l\dd l\,\Qd(l)(\mathrm dD_1)\Qd(l)(\mathrm dD_2)\,\dd\theta ,
 \qquad\theta\in\R/\mathbb Z ,
\end{equation}
where $\dd\theta$ is uniform probability and origins for the length coordinates can be chosen
independently of the gluing. After three normalized samples and embedding, the single kernel
$\Qd(l)$ in \eqref{ahs} becomes
\begin{equation}\label{embedded}
 \doteq\ l^{-3}\frac{2}{l}
 e^{(1-2/\ep)t^0}\PP_X(\mathrm dX),\quad
 L^0=\int_\T e^{S^0_\gamma/2}\dd N_\gamma,\qquad
 t^0=2\log(l/L^0).
\end{equation}
Here the scaled field is $S^0_\gamma+\gamma X+t^0$ and its measures are as in \eqref{triple}.
\end{lemma}

\begin{proof}
Theorem~1.1 of \cite{ahs} gives the image of \eqref{ahs} under welding with a uniform relative
shift. For a welded sample, cutting along the distinguished Jordan curve recovers the two open
components with the restrictions of the quantum field, up to their conformal coordinates. This is
part of the welding construction \cite[\S2.4]{ahs}. The two copies of the common boundary are
identified by quantum length with opposite orientations. Labeling recovers the symmetric ordered
law. Taking the difference appropriate to the two orientations of independent uniform origins
leaves one uniform phase. Changing origins by the new marks translates the phase given the two
marked surfaces, preserving its uniform law.

For clarity, these operations can be realized measurably in embedded coordinates. Choose the
first points of a countable dense set in the two open components, using a fixed ordering followed
by the fair label. Component membership can be tested by paths made of finitely many rational
coordinate segments in open charts avoiding the compact loop. Normalized Riemann maps at interior
points are Borel by kernel convergence, using a spherical chart with a selected point of the
other component at infinity. One may exhaust each component by connected rational polygonal
interiors containing the base point, filling holes within the simply connected component. The
normalized maps are limits on compact subsets. Boundary values are radial limits by the Jordan
property. Field pullback against interior smooth tests is measurable by change of variables.
Chaos measures can be obtained by measurable limits of regularizations on this full-measure
class, using a common almost sure subsequence on a countable finite-measure exhaustion if needed.
Equivalently one may use the cut kernels supplied by the welded representation. The $E$-valued
versions below use the Gaussian realization of the embedded distributions. We specify this
extension to tests at the boundary in \toS{gauss}.

The normalized law $\Qd(l)/m_\gamma(l)$ is the unit boundary length disk of Duplantier, Miller
and Sheffield \cite[Definition~4.21 and the scaling argument following it]{dms} with $2\log l$
added to the scaled field. Indeed, in the strip construction \cite[Definition~2.1]{ahs} the
constant $c$ has exponential density independently of the shape. If the shape has length $B$,
substituting $l=B e^{\gamma c/2}$ factors this density into a power of $l$ times a function of
the shape. Forgetting the ends with weight $l^{-2}$ leaves the conditional shape unchanged. The
weight-two unit-length law here is the usual doubly marked disk with its ends forgotten. Indeed
the parameter $\beta$ of \cite[Definition~2.1]{disks} is $\gamma$, and the Bessel excursion
dimension $2+2(\beta-Q)/\gamma=3-4/\ep$ agrees with \cite[\S3.2.1]{unitlaw}. Sampling a third
typical point and using the resampling property above gives precisely the triply marked unit disk
in \cite[Corollary~1.2]{unitlaw}. Cyclic reordering is equivalent to conditioning labeled samples
on their specified cyclic order since interchanging samples 2 and 3 preserves their joint law.

That corollary gives the scaled field $S^0_\gamma+\gamma X-2\log L^0$ with probability
proportional to $(L^0)^{(2Q-3\gamma)/\gamma}\PP_X$. The boundary identity $G(z,r)=-2\log|z-r|$
explains the factor $\ep/2$ in each chart insertion. With $l$ restored, the exponent of $L^0$ is
$4/\ep-2$. Thus, by \cite[Lemma~2.4]{ahs},
\[
 m_\gamma(l)(L^0)^{4/\ep-2}\doteq
 l^{-4/\ep-2}(L^0)^{4/\ep-2}
 =l^{-4}e^{(1-2/\ep)t^0}.
\]
Absorb the scalar 2 into the normalization in \eqref{embedded}. We retain it to display the
Jacobian $\dd t^0=2\dd l/l$. The identity need only hold for almost every $l$, which suffices
also for the product of the two kernels.
\end{proof}

\subsection{The Gaussian Shift at a Fixed Length}
For any background $B$ on the disk and its boundary write
\[
 A_\gamma^B=\int_\D e^B\dd M_\gamma,\qquad
 L_\gamma^B=\int_\T e^{B/2}\dd N_\gamma,\qquad
 t_B(l,X)=2\log(l/L_\gamma^B).
\]
A constant shift by $t$ multiplies the masses by $e^t$ and $e^{t/2}$, respectively. All formulas
at this stage are identities of nonnegative integrals.

\begin{lemma}[Insertion at Fixed Perimeter]\label{shift}
After multiplication by \eqref{W}, the embedded kernel \eqref{embedded} acting on any nonnegative
observable of the triple is, up to the same scalar,
\begin{equation}\label{post}
 l^{-3}\frac{2}{l}
 \exp\!\left\{\frac{(\delta-\ep/2)t_B-\Lambda e^{t_B}A_\gamma^B-\lp l}{\ep}\right\}
 \PP_X(\mathrm dX),\qquad B=S_{\gamma,\rho},\quad t_B=t_B(l,X).
\end{equation}
The observable is evaluated at \eqref{triple} with $B,t_B$ replacing $S,t$.
\end{lemma}
\begin{proof}
The two contributions to the source in \eqref{W} are $\gamma\pair{X}{\tau}$ and $t^0(\sigma-3\ep/2)$. In particular
\[
 (1-2/\ep)t^0+(\sigma-3\ep/2)t^0/\ep
             =(\delta-\ep/2)t^0/\ep .
\]
The variance of $\pair{X}{\tau}$ is $\pair{G\tau}{\tau}$. By the Gaussian translation formula its
normalized exponential with coefficient $1/\gamma$ replaces $X$ by $X+G\tau/\gamma$ in every
remaining factor. The potential $G\tau$ is smooth on $\overline\D$ and has boundary mean zero.
Consequently the chaos multipliers are $e^{G\tau}$ and $e^{G\tau/2}$. In particular $L^0$ becomes
$L_\gamma^B$, so $t^0$ becomes $t_B$ at the \emph{same} $l$. This last substitution is necessary
even for an observable depending only on area. The kernel factor $2/l$ is unchanged. Truncation
and monotone convergence justify the translation with arbitrary nonnegative observables.
\end{proof}

\subsection{One Integral for the Three Laws}\label{integral}
Use a side index $i$ and $k=1$ or 2 retained disks. In the following integral let $X_i$ be
independent copies of $X$. Set
\[
 u=2\log l,\quad A_i^0=A_\gamma^{B_i},\quad L_i^0=L_\gamma^{B_i},\quad
 t_i=u-2\log L_i^0,\quad q_{i,\gamma}=\delta_i-\ep/2 .
\]
Here the superscript on $A_i^0,L_i^0$ denotes zero constant at the new background. Define
\begin{align}
 \Phi_\gamma(u)&=\sum_{i=1}^k\big(q_{i,\gamma}t_i-\Lambda_i e^{t_i}A_i^0
                          -\Lambda_{\partial,i} e^{u/2}\big)-b_\gamma u,\label{Phi}\\
 \mathfrak Z_\gamma&=\int_\R \E e^{\Phi_\gamma(u)/\ep}\dd u .\label{common}
\end{align}
Each output triple is given by \eqref{triple} with $B_i,X_i,t_i$. We use the following choices.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Law & $k$ & extra factor in $\dd u$ & $b_\gamma$ & $b=\lim b_\gamma$\\
\midrule
Disk or compensated cut & 1 & $1$ & $0$ & 0\\
Uncompensated cut & 1 & $l^{-4/\ep-4}$ & $2+2\ep$ & 2\\
Both sides retained & 2 & $l^{-6}$ & $3\ep$ & 0\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[Exact Disintegration]\label{disprop}
The weighted laws of Theorems~\ref{one} and~\ref{two} have the representation \eqref{common} up
to fixed positive scalars, with backgrounds \eqref{Srho}. For the disk itself use $B=S$ and the
first row, with $\mathfrak Z_\gamma=Z_\gamma$ exactly. In any row the mass diverges if $\sum_i
q_{i,\gamma}\le b_\gamma$.
\end{proposition}
\begin{proof}
In \eqref{ahs} integrate the unused side to obtain $m_\gamma(l)$. Once \eqref{post} is inserted,
the length prefactor becomes $l m_\gamma(l)l^{-3}\dd u$. Multiplication by \eqref{compensator}
cancels it. At fixed $X$, $\dd u=\dd t_B$ and $l=e^{t_B/2}L_\gamma^B$, giving exactly the disk
integral after cancellation. With both sides kept the prefactor before the change to $u$ is
instead
\[
 l\dd l\,\big(l^{-3}2/l\big)^2=2l^{-6}\dd u.
\]
The phase remains independent and uniform because both weights use only the individual charts.
Finally, at fixed fields with finite positive masses the integrand as $u\to-\infty$ is asymptotic
to a positive constant times $\exp\{(\sum q_{i,\gamma}-b_\gamma)u/\ep\}$. This proves divergence
including equality. Finiteness and positivity of the individual masses are also established
below.
\end{proof}

In particular a product of two normalized fixed-length disk laws would miss the factor $l
m_\gamma(l)^2\dd l$ in \eqref{ahs}. Even the unweighted sphere and loop give an infinite mass
near zero. Separately, using unnormalized length sampling instead of the three probability
samples would change \eqref{compensator} to $1/(l m_\gamma(l))$.

\section{A Joint Gaussian Large Deviation Principle}\label{gauss}
\subsection{Deterministic Backgrounds and the Rate Space}

We use either $B_\gamma=S$ or $B_\gamma=S_{\gamma,\rho(\gamma)}$ for any
$\rho(\gamma)\downarrow0$. We include the fixed-$\gamma$ convergence needed for \eqref{post}.
\begin{lemma}[Removing Insertions]\label{bg}
The backgrounds converge to $S$ in $L^2(\D)$ and pointwise off the finitely many marked points,
also on $\T$. This holds along the stated diagonals and as $\rho\downarrow0$ for fixed small
$\gamma$. For some $r>1$, the weights $e^{B_\gamma}$ and $e^{B_\gamma/2}|_\T$ have deterministic
$L^r$ majorants independent of both parameters. The conclusion holds also after multiplying by
the respective first moment densities of the chaos measures, possibly decreasing $r$. Each
component has a fixed open patch where the resulting densities are uniformly bounded below by a
positive constant.
\end{lemma}

\begin{proof}
For a marked point $w$ and $x\in\overline\D$, averaging $\log(1/|x-z|)$ against $P_{\rho,w}$
gives $\log(1/(|x-w|+\rho))+O(1)$. For $|x-w|\ge6\rho$ this follows by distance comparison. In
the remaining ball rescale by $\rho$ and use boundedness of the rescaled density and local
integrability of the logarithm. At an interior mark the reflected logarithm is bounded. At a
boundary mark it obeys the same upper bound by $|1-x\bar z|\ge|x-z|$ and the reverse estimate up
to an additive constant after taking logs, since $|1-x\bar z|\le |x-w|+3\rho$. All kernels are
bounded below by $-2\log2$. Thus each positive charge contributes at most a constant times
$|x-w|^{-\chi_i}$ or $|x-w|^{-b_j}$ to the exponential near its mark. At a chart point the
negative smeared source is bounded above in the potential and $e^{S_\gamma^0}$ contributes order
$\ep$ there. The neighborhoods may be chosen disjoint.

The boundary orders are halved for the length measure. Since every order is strictly below two, a
common exponent strictly above one exists in the two dimensions. The first moment densities in
the Wick representation are
\begin{equation}\label{m1}
 a_{\gamma,1}(x)=(1-|x|^2)^{-\ep/2},\quad
 a_{\gamma,1/2}(x)=\exp(O(\ep)),\quad x\in\D,\ \T\ \text{respectively},
\end{equation}
by \cite[Propositions~2.1--2.2]{hrv}. Only a uniform $O(\ep)$ bound on the boundary logarithm is
used. H\"older's inequality absorbs the bulk density by reducing the upper bound on $\gamma$. The
same estimates dominate the absolute potentials by a sum of absolute logarithms plus a constant.
Convergence follows by averaging away from the poles, with cancellation at the auxiliary marks in
the limit. Uniform convergence on compact patches avoiding all marks gives the last assertion.
\end{proof}

Put $\V=\{v\in H^1(\D):\m v=0\}$ with $\norm{v}_{\V}^2=2D(v)$. For $w\in\overline\D$ and smooth
$h$ the Green formula reads
\begin{equation}\label{green}
 \frac1{2\pi}\int_\D \nabla G(x,w)\cdot\nabla h(x)\dd A(x)=h(w)-\m h .
\end{equation}
Indeed the exterior normal derivative equals $-1$ off the pole. At a boundary pole the logarithm
doubles and the small arc has asymptotic angle $\pi$, giving the same flux $2\pi$. The boundary
mean of $G$ vanishes by the circle mean of the logarithm. The potential of a smooth bulk density
represents its integration functional on $\V$ by \eqref{green}. These potentials have dense span
there, since the functionals separate points. Hence $\V$ is the Cameron--Martin space of $X$.

For the realization on $E$, start with the area-mean-zero Neumann GFF and subtract its boundary
average. The latter is a Gaussian variable given by the bounded trace-average functional on the
area-centered Dirichlet space. For example one may take its series in the same Gaussian
coordinates as the field. This centering has covariance \eqref{G} by \eqref{green} and the
boundary mean condition. The area-centered field is $E$-valued since the positive Neumann
eigenvalues satisfy $\lambda_j\asymp j$ and $\sum_j\lambda_j^{-1}(1+\lambda_j)^{-1}<\infty$. The
correction is an ordinary random constant.

An interior distribution alone need not determine a general element of $E$. Here fix a smooth
orthonormal basis of $H^1$ obtained from Neumann eigenfunctions. Recover each pairing by
multiplying the test by smooth interior cutoffs increasing to one, with excluded collar widths
$2^{-n}$. The variances of the omitted Gaussian pairings are summable by the $L^2$ operator bound
for $G$ and boundedness of each fixed basis function. Indeed the two logarithms are square
integrable on $\D^2$ by \eqref{G} and $|1-z\bar w|\ge|z-w|$. Thus every pairing converges almost
surely, simultaneously on this countable family. The $L^2$ backgrounds and constants cause no
difficulty. Taking these coefficients and reconstructing on the square-summable set gives a Borel
version consistent with the embedded fields and their reweightings.

\subsection{Exponential Approximation of Both Measures}
Use the disjoint union $\mathcal B=\overline\D\sqcup\T$ with reference measure $m=\dd A\sqcup\dd
s$. Write $p=1$ on the first component and $p=1/2$ on the second. Put
\[
 w_\gamma=e^{pB_\gamma}a_{\gamma,p},\qquad w=e^{pS}.
\]
By Lemma~\ref{bg}, $w_\gamma\to w$ almost everywhere with a common $L^r(m)$ majorant $H$. Write
$v$ also for its trace on the second component. The exponential bounds on a smooth compact
surface with boundary \cite[Proposition~2.3, applied without poles]{cer} give
\begin{equation}\label{exp}
 \sup_{\norm v_{H^1}\le M}\int_{\mathcal B}e^{a|v|}\dd m<\infty
             \qquad(M,a<\infty,\ a>0).
\end{equation}
Indeed one subtracts the area average and applies the bounds to both signs and the required
multiples of the centered function. Compactness into bulk and trace $L^2$, followed by uniform
integrability, gives convergence of $e^{pv}$ in all finite $L^j$ under weak $H^1$ convergence.
These facts also give continuity of the weighted integrals on weakly compact $H^1$ balls.

Take $J_s$ to be smooth probability averaging at radius $s$ about $(1-2s)x$, using a fixed smooth
density supported in the open unit ball, for $0<s<1/4$. It is continuous from $E$ to
$C(\overline\D)$ for each $s$. Write $K_{s,t}(x,y)=\E[J_sX(x)J_tX(y)]$. Away from $x=y$ these
covariances converge to $G(x,y)$, and
\begin{equation}\label{kern}
 -2\log2\le K_{s,t}(x,y)\le C+2\log^+(1/|x-y|).
\end{equation}
This holds also when one or both averages are admissible circles or boundary arcs in the
construction of the chaos. For separation above $12\max(s,t)$ use distance comparison and
$|1-z\bar w|\ge|z-w|$. Otherwise average first against the larger kernel of radius $R=\max(s,t)$.
The mass it assigns to any ball of radius $aR$ is at most $C a$ for $0<a<1$, by the bounded
density after scaling or the chord formula for arcs of length at least $cR$. Integration in
$-\log a$ gives the asserted bound.

For $\alpha>0$ write
\[
 W_{\alpha,s}(x)=\exp\!\left(\alpha p(x)J_s X(x)-
                  \tfrac12\alpha^2p(x)^2 K_{s,s}(x,x)\right).
\]
We use $s=0$ in an integral to denote its Wick limit. For bounded real $f$ on $\mathcal B$ set
$Z_{\alpha,s}(f,g)=\int f g W_{\alpha,s}\dd m$.

\begin{lemma}[Uniform Approximation]\label{approx}
For every continuous $f$ and $\xi>0$,
\begin{equation}\label{super}
 \lim_{s\downarrow0}\limsup_{\gamma\downarrow0}\ep\log\PP
 \left(\left|Z_{\gamma,0}(f,w_\gamma)-
              \int_{\mathcal B}fw e^{p J_s(\gamma X)}\dd m\right|>\xi\right)
 =-\infty .
\end{equation}
The two measures in $Z_{\gamma,0}(f,w_\gamma)$ are $e^{B_\gamma}M_\gamma$ and $e^{B_\gamma/2}N_\gamma$.
\end{lemma}
\begin{proof}
Choose $\alpha>0$ so small that $2\alpha^2 r/(r-1)<1$. Mixed Wick second moments equal
$\exp\{\alpha^2 p(x)p(y)K_{s,t}(x,y)\}$. By \eqref{kern},
\[
 H(x)H(y)(1+|x-y|^{-2\alpha^2})\in L^1(m\otimes m)
\]
by H\"older, even for the two boundary variables. Expand the square of
$Z_{\alpha,s}-Z_{\alpha,t}$. The mixed kernels tend to the same value almost everywhere. Taking
absolute values of their combined difference before integration gives
\[
 \lim_{s\downarrow0}\ \sup_{|g|\le H}
 \norm{Z_{\alpha,0}(f,g)-Z_{\alpha,s}(f,g)}_2=0 .
\]
Here existence of the limit for each $g$ follows first by the same two-cutoff argument. This also
works at every smaller coupling. Comparison with circle averages on compact subsets and
exhaustion using the first moments \eqref{m1} identify the limits with the stated chaos
integrals. On $\T$ one uses the boundary arcs directly.

For $0<\gamma<\alpha$ put $p_\gamma=1+\alpha^2/\ep$. The Gaussian Mehler operator with parameter
$\gamma/\alpha$ sends $W_{\alpha,s}$ to $W_{\gamma,s}$ by averaging over an independent copy.
Nelson's inequality \cite[\S1]{bbg} contracts $L^2$ into $L^{p_\gamma}$ at this parameter, first
on finite Gaussian coordinates and then by density on the entire Gaussian space. Thus, as in
\cite[\S3]{unit},
\[
 \norm{Z_{\gamma,0}(f,w_\gamma)-Z_{\gamma,s}(f,w_\gamma)}_{p_\gamma}
 \le \norm{Z_{\alpha,0}(f,w_\gamma)-Z_{\alpha,s}(f,w_\gamma)}_2 .
\]
The deterministic density $w_\gamma$ stays fixed under the operator. Markov's inequality and $\ep
p_\gamma\to\alpha^2$ give \eqref{super} with the Wick approximation. At fixed $s$, the error in
replacing it by the displayed ordinary integral is bounded by
\[
 \norm f_\infty e^{C_s\norm{\gamma X}_E}
 \norm{w_\gamma e^{-\ep p^2 K_{s,s}(\cdot,\cdot)_{\rm diag}/2}-w}_{L^1(m)}.
\]
The last factor tends to zero by dominated convergence at fixed $s$. Fernique's bound on
$\norm{\gamma X}_E$ shows that this error exceeds $\xi$ with superexponentially small
probability. This proves \eqref{super}.
\end{proof}

\begin{proposition}[The Shape Before Weighting]\label{shape}
The random variables
\[
 \big(\gamma X,e^{B_\gamma}M_\gamma,e^{B_\gamma/2}N_\gamma\big)
\]
satisfy a good LDP on $\mathcal X$ at speed $\ep^{-1}$ with cost $D(v)$ at
$\big(v,e^{S+v}\dd A,e^{(S+\Tr v)/2}\dd s\big)$, $v\in\V$, and infinity elsewhere.
\end{proposition}

\begin{proof}
The Gaussian LDP on the separable Hilbert space $E$ \cite[Theorem~1.1]{baldi} gives cost $\norm
v_\V^2/2$ for $\gamma X$. At fixed $s$, attaching $w e^{pJ_s v}\dd m$ to the input is a
continuous map on $E$. Lemma~\ref{approx} gives exponentially good approximations for the weak
metric on the pair of measures. Indeed use a countable uniformly dense family in the unit ball of
continuous tests, including the constant one, and a summable weighted sum of truncated absolute
differences. At fixed accuracy only finitely many tests are needed.

We verify uniform convergence of the deterministic maps on each Gaussian sublevel. The averages
$J_s$ are uniformly bounded $H^1\to H^1$ by Jensen and the change of variables
$x\mapsto(1-2s)x+sz$ at fixed integration point $z$. Moreover
$\norm{J_sv-v}_{L^2(\D)}\le Cs\norm v_{H^1}$ by integrating the gradient on the segment and using
the same Jacobian bound. Interpolation into $H^{3/4}$ and the trace theorem give uniform
convergence also in trace $L^2$. By \eqref{exp}, the exponentials therefore converge uniformly in
every finite $L^j$ on the bounded set, and H\"older gives convergence after weighting.

For completeness let $F_s$ denote these maps and $F$ their limit on the finite-cost set. The
latter is continuous on each compact Gaussian sublevel by uniform convergence, so its images are
compact. If a closed set misses the image of a sublevel, it has positive distance from that
image. For small $s$ its sufficiently small closed enlargement still misses the $F_s$ image of
the same sublevel. The Gaussian upper bound and the exponentially good approximation give the
upper bound at that level. For an open set containing $F(v)$, take a ball with closure inside it.
For small $s$, $F_s(v)$ lies inside the concentric half-ball, and the approximation error can be
made to have cost above $D(v)$. The Gaussian lower bound on the preimage of the half-ball
survives subtracting this error. Optimization proves the claim.
\end{proof}

\section{Small Masses and Negative Moments}\label{moments}

The LDP of Proposition~\ref{shape} controls small fixed neighborhoods. To integrate the length
constraint we also need bounds on inverse powers with diverging exponents. The following finite
Gaussian inequality gives these bounds without a variance estimate at a point.

\begin{lemma}[Transport and Tangent Lines]\label{tangent}
Let $\xi$ be standard Gaussian in $\R^n$, $a_i\in\R^n$, $K_{ij}=a_i\cdot a_j$, $c_i\ge0$ and
$p_i>0$, for finitely many indices $i$. Define
\[
 W_i(\xi)=\exp\{\gamma p_i a_i\cdot\xi-\tfrac12\ep p_i^2 K_{ii}\},
 \qquad V(\xi)=\sum_i c_i W_i(\xi).
\]
For arbitrary real $u_i$ let $r_i=c_i e^{p_i u_i}$. Then
\begin{equation}\label{T}
 -\ep\log\E e^{-V(\xi)/\ep}
 \ \ge\ \sum_i r_i(1-p_i u_i)
   -\tfrac12\sum_{i,j}p_i p_j r_i r_j K_{ij}e^{\ep p_i p_j K_{ij}} .
\end{equation}
\end{lemma}
\begin{proof}
Write $\mu$ for the standard Gaussian law, and let $\nu$ have density $e^{-V/\ep}/\E e^{-V/\ep}$
relative to $\mu$. This density is bounded, and the entropy is finite. By the Gaussian transport
inequality \cite[Theorem~1.5 and Proposition~1.9]{transport}, there exists a coupling
$\xi\sim\mu$, $\zeta\sim\nu$ with
\[
 \tfrac12\E|\zeta-\xi|^2\le\operatorname{Ent}(\nu\mid\mu).
\]
Put $h=\gamma(\zeta-\xi)$. The Gibbs identity gives
\[
 -\ep\log\E e^{-V(\xi)/\ep}
 =\E V(\zeta)+\ep\operatorname{Ent}(\nu\mid\mu)
 \ge \E\big[V(\zeta)+\tfrac12|h|^2\big].
\]
For every coupled pair,
\[
 W_i(\zeta)=W_i(\xi)e^{p_i a_i\cdot h}
 \ \ge\ W_i(\xi)e^{p_i u_i}(1-p_i u_i+p_i a_i\cdot h).
\]
Set $L=\sum_i p_i r_i W_i(\xi)a_i$. The linear term and the quadratic cost satisfy $L\cdot
h+|h|^2/2\ge-|L|^2/2$. Now $\E W_i=1$ and $\E W_iW_j=e^{\ep p_i p_j K_{ij}}$. Taking expectations
yields \eqref{T}.
\end{proof}

\begin{lemma}[A Bound on One Patch]\label{neg}
Let $R_\gamma$ denote either $A_\gamma^{B_\gamma}$ or $L_\gamma^{B_\gamma}$. For every fixed
$a>0$ there is $C_a<\infty$ such that, uniformly for all sufficiently small $\gamma$ and all
admissible small $\rho$,
\begin{equation}\label{negmom}
  \E R_\gamma^{-a/\ep}\le e^{C_a/\ep}.
\end{equation}
Also there exists $a_*>0$ such that $\E R_\gamma^{a_*/\ep}\le e^{C/\ep}$ under the same conditions.
\end{lemma}
\begin{proof}
Choose a smooth nonnegative density $\varphi$ of mass one supported on an open patch from
Lemma~\ref{bg}, using just one component of $\mathcal B$. For some constant $c>0$,
\[
 R_\gamma\ge c Z,\qquad Z=\int \varphi W_{\gamma,0}\dd m.
\]
This lower bound uses a patch of positive area or a boundary arc of positive length. For all
$\lambda,r_0>0$ we claim
\begin{equation}\label{lap}
 -\ep\log\E e^{-\lambda Z/\ep}
 \ \ge\ r_0(1+\log(\lambda/r_0))-C r_0^2 .
\end{equation}
First smooth the field with $J_s$. Apply Lemma~\ref{tangent} to a quadrature with probability
weights $\omega_i$ for $\varphi\dd m$, using $c_i=\lambda\omega_i$ and $p_i
u_i=\log(r_0/\lambda)$. Then $r_i=r_0\omega_i$. Every finite vector of averages has a Gram
representation. For fixed $s$ the integrands are continuous on the compact patch, and bounded
convergence applies to the Laplace exponential as the mesh tends to zero. The quadratic term in
\eqref{T} becomes $r_0^2/2$ times
\[
 \iint p(x)p(y) K_{s,s}(x,y)e^{\ep p(x)p(y)K_{s,s}(x,y)}
                  \varphi(x)\varphi(y)\dd m(x)\dd m(y).
\]
By \eqref{kern} the absolute value of this double integral is bounded by the integral of a constant times
$(1+\log^+(1/|x-y|))(1+|x-y|^{-1/2})$ against the two patch probabilities, for $\ep\le1/4$. This
is finite uniformly in $s$. The $L^2$ convergence in Lemma~\ref{approx} at fixed $\gamma$ gives
\eqref{lap}. The mesh limit precedes the smoothing limit.

For $a>0$, Tonelli and the Gamma integral give
\[
 \E Z^{-a/\ep}=\frac{\ep^{-a/\ep}}{\Gamma(a/\ep)}
      \int_0^\infty \lambda^{a/\ep-1}\E e^{-\lambda Z/\ep}\dd\lambda .
\]
Below one the integral is at most $\ep/a$. Above one, choose $r_0>a$ in \eqref{lap} to bound it
by $\exp(C_{r_0}/\ep)\ep/(r_0-a)$. Stirling's formula bounds the prefactor by $\exp(C'_a/\ep)$.
This proves \eqref{negmom}, including positivity almost surely. For the positive moment use the
same Mehler contraction as in Lemma~\ref{approx} for a single component with its full density.
The $L^2$ norm at $\alpha$ is bounded by the common-majorant estimate, so
$\norm{R_\gamma}_{1+\alpha^2/\ep}\le C$. Take $a_*=\alpha^2$.
\end{proof}

Applying the patch argument on a smaller subarc avoiding the marks in each of a countable base of
boundary arcs gives full support almost surely. The second moment measure of length gives zero
mass to the diagonal by the integrable density in Lemma~\ref{approx}, hence the measure is
atomless. The conclusions hold also under the finite reweightings below.

\begin{cor}[Asymptotics of Negative Moments]\label{asympneg}
Let $R(v)=A_S(v)$ or $L_S(v)$ according to the choice of $R_\gamma$. For $a_\gamma\to a>0$,
\[
 \lim_{\gamma\downarrow0}\ep\log\E R_\gamma^{-a_\gamma/\ep}
      =-\min_{v\in\V}\{D(v)+a\log R(v)\}.
\]
\end{cor}
\begin{proof}
Between $e^{-M}$ and $e^M$ the exponent converges uniformly and Proposition~\ref{shape} applies
by subdivision into intervals. For $R_\gamma<e^{-M}$ bound the expectation by $e^{-M/\ep}\E
R_\gamma^{-(a_\gamma+1)/\ep}$, using \eqref{negmom} with a larger fixed exponent and $1$ as a
bound on masses above one. Above $e^M$ use $e^{-a_\gamma M/\ep}$. For the lower bound each
finite-cost configuration eventually lies strictly inside the truncation. Finally $\log
R(v)\ge-C(1+\sqrt{D(v)})$ by Jensen on a patch and Poincar\'e with $\m v=0$. Weak compactness and
\eqref{exp} give attainment.
\end{proof}

\section{Integration Over the Common Perimeter}\label{integrate}

We prove a slightly more general integral result. On each side replace $\delta_i$ in \eqref{Phi}
by any fixed $q_i>0$, so $q_{i,\gamma}=q_i-\ep/2$. Assume $b_\gamma\ge0$, $b_\gamma\to b$, and
\begin{equation}\label{margin}
 \Delta=\sum_i q_i-b>0.
\end{equation}
We allow smooth spatial densities $a_i>0$ and $d_i\ge0$ on $\overline\D$ and $\T$. In \eqref{Phi}
replace the area and length penalties by
$e^{t_i}\int a_i e^{B_i}\dd M_{\gamma,i}$ and $e^{t_i/2}\int d_i e^{B_i/2}\dd N_{\gamma,i}$. The
definition of $L_i^0$ always uses the unweighted total perimeter. Write $A_{S_i}[a_i](h_i)$ and
$L_{S_i}[d_i](h_i)$ for the corresponding deterministic integrals.
\begin{proposition}[Common Perimeter Integral]\label{pressure}
With these conventions and either choice of backgrounds in Lemma~\ref{bg}, $\mathfrak Z_\gamma$
is finite and positive for small $\gamma$ and
\[
 \lim_{\gamma\downarrow0}\ep\log\mathfrak Z_\gamma=-\min\mathcal J_b .
\]
The output triples satisfy a good LDP at speed $\ep^{-1}$. On $\big(T_{S_i}(h_i)\big)_{i\le k}$
with equal lengths $l=L_{S_i}(h_i)$ the rate is $[\mathcal J_b]$, where
\begin{equation}\label{Jb}
 \mathcal J_b=\sum_{i=1}^k
 \left(D(h_i)-q_i\m h_i+A_{S_i}[a_i](h_i)+L_{S_i}[d_i](h_i)\right)
       +2b\log l .
\end{equation}
The rate is infinite elsewhere. For one disk equality of lengths imposes no constraint.
\end{proposition}

\begin{proof}
\lead{The negative tail.}
Set $\Delta_\gamma=\sum_i q_{i,\gamma}-b_\gamma\ge\Delta/2$ for small $\gamma$. For $u<-M$ drop
both penalties. Independence and Lemma~\ref{neg} give
\begin{equation}\label{lefttail}
 \int_{-\infty}^{-M}\E e^{\Phi_\gamma(u)/\ep}\dd u
 \le \frac{\ep}{\Delta_\gamma}e^{-\Delta_\gamma M/\ep}
       \prod_i\E (L_i^0)^{-2q_{i,\gamma}/\ep}
 \le \frac{2\ep}{\Delta} e^{(C-\Delta M/2)/\ep}.
\end{equation}
Bounded varying positive exponents are covered by $1$ plus a larger fixed inverse power.

\lead{The positive tail.}
Take $a_0>0$ below all the area densities. For $s>0$,
\[
 \sup_{t\in\R}\{s t-a_0 A e^t\}=s\log(s/a_0)-s-s\log A .
\]
With $s=q_{i,\gamma}$ this bounds the integrand for $u\ge0$ by
\begin{equation}\label{envelope}
 U_\gamma=e^{C/\ep}\prod_i (A_i^0)^{-q_{i,\gamma}/\ep},
 \qquad \E U_\gamma^2\le e^{C'/\ep}.
\end{equation}
If $L_1^0\le e^{u/4}$, then $t_1\ge u/2$. In that factor take $s=q_{1,\gamma}+1$ and subtract
$t_1$ to obtain an expectation bound $e^{(C-u/2)/\ep}$. On the complement, Cauchy--Schwarz,
\eqref{envelope} and the positive moment in Lemma~\ref{neg} give the bound $e^{(C-a_*u/8)/\ep}$.
Integrating these two exponentials over $u>M$ gives a logarithmic upper limit tending to
$-\infty$ as $M\to\infty$. This argument also works if both boundary penalties vanish.

\lead{Bounds on compact intervals.}
Work on $[-M,M]$ with normalized Lebesgue measure, restoring the harmless factor $2M$ afterwards.
By Proposition~\ref{shape} the independent inputs and $u$ have good product rate $\sum_iD(v_i)$
on the product of the shape graphs and the interval. This follows from rectangle lower bounds and
local rectangle upper bounds with exponential tightness. The latter holds along every sequence
$\gamma\downarrow0$ by the compact exhaustion below.

For fixed $M$ the bound \eqref{envelope} holds with an extra $e^{C_M/\ep}$. Discard
configurations with some $L_i^0<e^{-N}$ at a cost tending to infinity with $N$, by
Cauchy--Schwarz and \eqref{negmom}. The same argument lets us restrict the inputs to a compact
set whose complement has arbitrarily high exponential cost. On this compact set with lengths
bounded away from zero, $\Phi_\gamma$ is a continuous function of the input data and $u$
converging uniformly to $\Phi$ with $q_i,b$ in place of $q_{i,\gamma},b_\gamma$. The output map
converges uniformly there to the map obtained by adding $S_i+t_i$ to $v_i$ and scaling the
measures by $e^{t_i},e^{t_i/2}$. This uses $B_i\to S_i$ in $E$.

Here are the details of the compactness and tilting arguments. For a good LDP along a sequence
with speeds $s_n\to\infty$, fix $R>0$. For each $j\ge1$ use the closed-set bound outside the open
$1/j$-neighborhood of the $(R+2j)$-sublevel. The probability is eventually at most
$e^{-s_n(R+j)}$. Add finitely many compact sets to the sublevel to cover the exceptional indices
up to the same error by ordinary tightness. The intersection over $j$ of the closed
$1/j$-neighborhoods of these enlarged compact sets is closed and totally bounded in a complete
compatible metric. Its complement has probability at most $\sum_j e^{-s_n(R+j)}$. This proves the
asserted exponential tightness. Finite products follow by the union bound.

For a closed output set, restrict to the compact input set just described and take the closed
$\xi$-neighborhood of the output set under the limiting map. For small $\gamma$ this contains
every input in the restriction whose actual output belongs to the closed set. Subdivide the
bounded range of $\Phi$ into finitely many closed intervals of width $\xi$. Applying the input
upper bound to the intersections and using the upper endpoints in the exponential yields at most
$2\xi$ plus the supremum of $\Phi-\sum D$ on the enlarged constraint, in the logarithmic limit.
Let $\xi\downarrow0$ by compactness. For an open output set and an input of finite rate mapping
into it, take $M$ larger than $|u|$. An input neighborhood stays in the event, with $\Phi_\gamma$
within $\xi$ of the chosen value, by local continuity at positive lengths. Its LDP lower bound
gives $\Phi-\sum D-\xi$. The discarded logarithmic upper bounds tend to $-\infty$ by taking $M$
large and then the input restrictions sufficiently generous. All these arguments hold on every
sequence tending to zero. In particular they apply to the whole space for the normalizer.

\lead{Identification and compactness.}
The finite-cost inputs are exactly $v_i\in\V$ and $u\in\R$. Put
\[
 t_i=u-2\log L_{S_i}(v_i),\qquad h_i=v_i+t_i.
\]
The output has common length $l=e^{u/2}$. Conversely, given regular parts with common length $l$,
take $v_i=h_i-\m h_i$ and $u=2\log l$. Since $D(h_i)=D(v_i)$, the cost $\sum_i D(v_i)-\Phi$ is
exactly \eqref{Jb}.

To see that this cost is good, set $b_i=bq_i/\sum_jq_j<q_i$. Split $2b\log l$ as $\sum
b_i(t_i+2\log L_{S_i}(v_i))$. Jensen and the zero boundary means of $S_i,v_i$ give
$L_{S_i}(v_i)\ge2\pi$. The area integral is bounded below by $c\exp\{t_i-C\sqrt{D(v_i)}\}$ by
Jensen and Poincar\'e. Thus, up to an additive constant, a lower bound is
\[
 \sum_i\left[D(v_i)-(q_i-b_i)t_i+c\exp\{t_i-C\sqrt{D(v_i)}\}\right].
\]
Minimizing first over $t_i$ bounds all $D(v_i)$ on sublevels, then the displayed estimate bounds
$|t_i|$. Weak $H^1$ compactness, lower semicontinuity and \eqref{exp} preserve the common-length
constraint and give compact images in $\mathcal X^k$. Constants can always be chosen to match
lengths, so a finite minimum exists. Subtraction of its value now gives the normalized LDP.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{tar}--\ref{two}]
Apply Propositions~\ref{disprop} and~\ref{pressure} with the three rows of the table. With one
compensated disk, $\mathcal J_0=\F$, strictly convex by the positive area interaction. Projection
to the field gives \eqref{rate} on its first coordinate. With no compensation $b=2$, so the
limiting correction is $4\log l$ and $\Delta=\sigma-4$. At finite $\gamma$ the exponent at
$-\infty$ is $\Delta_\gamma=\sigma-4-5\ep/2$. For two sides
$\Delta_\gamma=\delta_1+\delta_2-4\ep$, eventually positive, and $b=0$. This gives \eqref{joint}.
A uniform phase has zero rate everywhere on its compact circle, so it can be adjoined by
independence.

It remains to justify the point-insertion limit at fixed small $\gamma$. On the same Gaussian
probability space, Lemma~\ref{bg} and the first moments give convergence of each weighted chaos
measure in expected total variation by integration of the absolute difference of the densities.
The deterministic fields converge in $L^2$. Since the limiting masses are positive, both the
output and the weight at each fixed $u$ converge in probability. On $|u|\le M$ the second moment
bound \eqref{envelope} with the extra constant is uniform in $\rho$. Uniform integrability gives
convergence against bounded continuous tests, followed by integration over the interval. Both
tails vanish uniformly in $\rho$ by the preceding proof. This gives convergence of the integrals
in \eqref{common} and their normalizations. Thus the law obtained by first taking
$\rho\downarrow0$ has the same representation with $B_i=S_i$. The diagonal claim was proved
directly in Proposition~\ref{pressure}. No absolute continuity between the limiting singular
field and the unmarked field is needed.
\end{proof}

\begin{cor}[Boundary Identification]\label{weldmap}
In Theorem~\ref{two} one can also keep the orientation-reversing boundary identification in the
uniform topology on circle maps. At finite cost it must have the form
\begin{equation}\label{cdf}
 x\longmapsto F_2^{-1}(\theta-F_1(x))\quad\bmod 1 ,
\end{equation}
where $F_i$ is the cumulative function of $\nu_i/l$ starting at $r_1$ in side $i$ and the circle
is parametrized by turns. The augmented rate is \eqref{joint} on this graph and infinite
elsewhere.
\end{cor}
\begin{proof}
Both random measures are atomless with full support by Lemma~\ref{neg} and the subsequent
observation. At finite cost the same holds by \eqref{graph}. At any such limit, weak convergence
implies uniform convergence of cumulative functions by a finite partition with small limiting arc
masses. The inverses converge uniformly by uniform continuity of the limiting inverse. The
matching rule in \eqref{ahs} now gives \eqref{cdf}. For a closed graph-output event take the
closure of its preimage within the ambient input space. At any finite-cost point of that closure,
this sequential continuity gives membership in the event. For an open event, each finite-cost
preimage has an ambient neighborhood mapping into it on the full-probability domain. The two LDP
bounds follow, and compact rate sublevels map to compact sets. If the phase is forgotten,
minimize over it.
\end{proof}

\section{Perimeter Densities and Linear Sources}\label{consequences}

\subsection{The Density and Conditional Law of the Perimeter}\label{densitysec}

\begin{cor}[Prescribed Perimeters]\label{profile}
Under Proposition~\ref{pressure} use the density $p_\gamma(l)$ of the common perimeter relative
to $\dd l$ specified by \eqref{common}. Write
\[
 J(l)=\min_{\substack{h_1,\ldots,h_k\\L_{S_i}(h_i)=l\ \mathrm{for\ all}\ i}}
                 \mathcal J_b(h_1,\ldots,h_k),\qquad l>0.
\]
Then $J$ is continuous and, locally uniformly on $(0,\infty)$,
\begin{equation}\label{local}
 \ep\log p_\gamma(l)\longrightarrow -J(l)+\min_{r>0}J(r).
\end{equation}
For any $l_\gamma\to l>0$, the normalized kernels at $l_\gamma$ satisfy a good LDP on $\mathcal
X^k$ with rate $\mathcal J_b-J(l)$ on the graph at common length $l$ and infinity elsewhere. The
kernels at a fixed perimeter for one side agree exactly with and without \eqref{compensator}.
This agreement holds even for $2<\sigma\le4$ if one normalizes the uncompensated kernel at that
length only.
\end{cor}
\begin{proof}
In the notation of \eqref{common} the density is
\[
 p_\gamma(l)=\frac{2}{l\mathfrak Z_\gamma}
                 \E\exp\{\Phi_\gamma(2\log l)/\ep\}.
\]
The expectation is strictly positive and finite by \eqref{envelope} on bounded $u$ intervals. It
is continuous by the same domination. This gives a particular version of the conditional kernels
at every $l>0$. Fix $l_\gamma\to l>0$. The compact-interval proof of Proposition~\ref{pressure}
applies with the variable $u$ replaced by the deterministic $u_\gamma=2\log l_\gamma$. The
product input now has rate zero in that coordinate at $2\log l$ and infinity at all other values.
The same second moment bound and removal of small lengths are uniform along this sequence. Thus
the log expectation multiplied by $\ep$ tends to $-J(l)$ and restricting the output to open and
closed sets gives the asserted conditional bounds.

Compact sublevels give lower semicontinuity of $J$. For the reverse inequality at $l$, add
$2\log(r/l)$ to every minimizing regular part. This gives a competitor at $r$ with cost tending
to $J(l)$ as $r\to l$. The sequential limit along every $l_\gamma\to l$ and compactness now give
local uniformity in \eqref{local}. Finally, every factor depending only on $l$ cancels from the
fixed-length probability, even when it prevents integration over $l$.
\end{proof}

For example, take the same data on both sides of Theorem~\ref{two}. Its perimeter cost is twice
the compensated one-disk cost, since the minimizations at a prescribed length separate. The two
conditional shapes are independent at each such length. For unequal data one adds the two
uncentered profiles first, then subtracts the minimum of the sum. This distinction matters when
the preferred perimeters differ.

\subsection{The Free Constant and Linear Sources}
For fixed $S$, let $\Z_\gamma(q;a,d)$ denote \eqref{disk} integrated with $\delta,\Lambda,\lp$
replaced by $q,a,d$, using spatially weighted masses as in \toS{integrate}. Define
\[
 \F_q(h;a,d)=D(h)-q\m h+A_S[a](h)+L_S[d](h),\qquad
 B(q;a,d)=\min_h\F_q(h;a,d).
\]
Proposition~\ref{pressure} shows $\ep\log\Z_\gamma(q;a,d)\to-B(q;a,d)$ for every fixed $q>0$
independently of $S$. If $d=0$, direct integration gives
\[
 \Z_\gamma(q;a,0)=\ep^p\Gamma(p)\E\left(\int_\D a e^S\dd M_\gamma\right)^{-p},
 \qquad p=q/\ep-1/2>0 .
\]
The case of two nonzero interactions cannot be reduced to this identity by dropping the area term.

\begin{cor}[Linear Response at the Deviation Scale]\label{source}
For real $f\in C^\infty(\overline\D)$ let $m_f=\int_\D f\dd A$, $q_f=\delta+m_f$, $k_f=G f$,
$a_f=\Lambda e^{k_f}$ and $d_f=\lp e^{\Tr k_f/2}$. Under the normalized disk law, if $q_f>0$ then
\[
 \lim_{\gamma\downarrow0}\ep\log\E_{\rm disk} e^{\pair Yf/\ep}
 =\pair Sf+D(k_f)-B(q_f;a_f,d_f)+B(\delta;\Lambda,\lp).
\]
If $q_f\le0$ the expectation is infinite.
\end{cor}
\begin{proof}
The constant contributes $m_ft/\ep$. The Gaussian translation by $k_f/\gamma$ adds $D(k_f)/\ep$
to the logarithm since $\pair{k_f}f=2D(k_f)$ by \eqref{green}. The remaining ratio is exactly
$\Z_\gamma(q_f;a_f,d_f)/\Z_\gamma(\delta;\Lambda,\lp)$. Smoothness of $k_f$ follows from the
Neumann problem with smooth data. For $q_f\le0$ the integral at $t=-\infty$ diverges. For fixed
$q_f>0$ the pressure limit applies. Completing the deterministic square using \eqref{green} also
identifies the answer with $\sup_y\{\pair yf-I_{\rm field}(y)\}$, where $I_{\rm field}$ is the
field rate in Theorem~\ref{tar}.
\end{proof}

\subsection{A Gamma Integral That Retains Both Interactions}

Assume $\lp>0$. In \eqref{disk} set $A=A_\gamma^S$, $L=L_\gamma^S$ and $R=A/L^2$. The
substitution $y=e^{t/2}L$ has range $(0,\infty)$. Put $T=(\lp/\ep)y$ and
$s_\gamma=2\delta/\ep-1$. At fixed $X$ the integral over $t$ becomes
\begin{equation}\label{gam}
 2\left(\frac{\ep}{\lp L}\right)^{s_\gamma}
 \Gamma(s_\gamma)\,
 \E_T\!\left[\exp\{-\ep\,(\Lambda R/\lp^2) T^2\}\right],
 \qquad T\sim\mathrm{Gamma}(s_\gamma,1).
\end{equation}
We use unit rate for the Gamma law. Although the coefficient of $T^2$ tends to zero, the shape of
the Gamma law tends to infinity.

\begin{lemma}[Frozen Mass Ratio]\label{scalarcheck}
Fix $R>0$ independently of $\gamma$. Write $b=2\delta$ and $c=\Lambda R/\lp^2$. Then
\begin{equation}\label{gamcost}
 \lim_{\gamma\downarrow0}\ep\log\E_T e^{-\ep c T^2}
 =-\min_{x>0}\{x-b-b\log(x/b)+cx^2\}<0 .
\end{equation}
\end{lemma}
\begin{proof}
For $x=\ep T$ the density is proportional to $x^{b/\ep-2}e^{-x/\ep}$. The numerator and
denominator are Laplace integrals with prefactor $x^{-2}$ and exponents $(b\log x-x-cx^2)/\ep$
and $(b\log x-x)/\ep$. At zero the integral up to $u<1$ is at most $u^{b/\ep-1}/(b/\ep-1)$. Above
a sufficiently large $M$, use $b\log x\le x/2$ and integrate $x^{-2}e^{-M/(2\ep)}$. On $[u,M]$
the elementary Laplace bounds follow by taking the maximum and integrating near a maximizer.
Subtracting gives \eqref{gamcost}. The minimum occurs at
\[
 x_*=\frac{2b}{1+\sqrt{1+8bc}},\qquad x_*+2cx_*^2=b.
\]
The first three terms in braces vanish only at $b$ and $cb^2>0$.
\end{proof}

\lead{An explicit value.} At $b=c=1$ the minimizer is $1/2$ and the cost is $\log 2-1/4$.
Replacing the expectation by $1$ would lose this entire cost. With random $R$, the remaining
factor $L^{-s_\gamma}$ also changes the law of the shape. Equation \eqref{gamcost} alone gives no
averaged limit.

\lead{Classical coordinates.}
For a fixed regular part $v$ of boundary mean zero let $A_0=\int_\D e^{S+v}\dd A$ and
$L_0=\int_\T e^{(S+\Tr v)/2}\dd s$. Differentiating \eqref{F} in $t$ shows that $u=e^{t/2}$
solves
\[
 \Lambda A_0u^2+\tfrac12\lp L_0u=\delta.
\]
Taking $x=\lp L_0u$ reproduces the equation for $x_*$ with $R=A_0/L_0^2$. Both interactions
survive at the leading scale.

\section{Cutting a Classical Field With Conical Singularities}\label{classicalsec}

We now work with log-area densities. The change of coordinates has coefficient two, the limit of
$\gamma Q$. We keep all smooth contributions of a pole on the opposite side of the loop.

\subsection{Finite Parts in the Plane and on the Two Disks}
Let $\eta$ be a bounded Jordan loop of finite Loewner energy $\IL(\eta)$, with Riemann maps
$f:\D\to\Omega$ and $g:\D^*\to\Omega^*$ onto its bounded and unbounded sides. Here
$\D^*=\{z:|z|>1\}\cup\{\infty\}$, $g(\infty)=\infty$, and $g(z)=az+b_0+O(1/z)$ near infinity.
Take distinct $p_j\in\C\setminus\eta$, $0<\chi_j<2$. Let $P$ be smooth away from the poles, equal
to $\chi_j\log(1/|z-p_j|)$ near each one and to $-4\log|z|$ for all large $|z|$. Set
\[
 Y=P+H,\qquad H\in H^1(\SC),\qquad
 U=Y\circ f+2\log|f'|,\quad V=Y\circ g+2\log|g'|,
\]
where the sphere has a smooth round metric. The class is independent of the interpolation used
for $P$. Write $f_j$ for the map on the side containing $p_j$, $w_j=f_j^{-1}(p_j)$,
$d_j=|f_j'(w_j)|$.

For a chart $B=\C,\D$ or the exterior disk, let $Z=Y,U,V$ respectively. Let $x_j$ range over the
finite poles in this chart, so $x_j=p_j$ in the plane and $x_j=w_j$ in a disk. Excise $|z-x_j|\le
r_j$ and, in an unbounded chart, $|z|\ge R$. Denote the remaining domain by $B_{\mathbf r,R}$.
Write $\bar Z_r(x)$ for the trace mean on the indicated Euclidean circle. Define
\begin{align}
 \mathcal E_B(Z)=\lim_{\substack{\mathbf r\to0\\ R\to\infty}}\bigg\{&
 \frac1{4\pi}\int_{B_{\mathbf r,R}}|\nabla Z|^2\dd A
 +\sum_j\left(-\chi_j\bar Z_{r_j}(x_j)+\frac{\chi_j^2}{2}\log\frac1{r_j}\right)\nonumber\\
 &+\mathbf1_{\{B\ne\D\}}\big(4\bar Z_R(0)+8\log R\big)\bigg\},\label{finitepart}\\
 \mathcal S_B(Z)&=\mathcal E_B(Z)+c_B\m Z+\Lambda\int_B e^Z\dd A,\qquad
 (c_{\C},c_{\D},c_{\D^*})=(0,2,-2).\label{actions}
\end{align}
The infinity term is omitted on $\D$ and the boundary mean is omitted on $\C$. The exterior trace
is taken from outside. The chart at infinity is the plane chart for the integrals, with
reciprocal coordinate used to specify regularity. The limits are independent in all radii. No
total-charge inequality is needed for this identity.

\begin{theorem}[Finite-Part Cutting Identity]\label{classical}
All the displayed actions exist and are finite. With the conventions in \eqref{finitepart}--\eqref{actions},
\begin{equation}\label{globalid}
 \mathcal S_{\D}(U)+\mathcal S_{\D^*}(V)
 =\mathcal S_{\C}(Y)+\IL(\eta)
     +\sum_j\left(\frac{\chi_j^2}{2}-2\chi_j\right)\log d_j .
\end{equation}
The two integrals of $e^{\Tr U/2}$ and $e^{\Tr V/2}$ against $\dd s$ on $\T$ coincide. If the two
disk actions include perimeter coefficients $\lambda_1,\lambda_2$, the right side gains
$(\lambda_1+\lambda_2)$ times this common length.
\end{theorem}

\begin{proof}
\lead{Existence of the finite parts.}
In a small pole neighborhood write $Z=\chi\log(1/|z-x|)+K$ with $K\in H^1$. Between radii $r$ and
$r_0$ the pure pole energy is $(\chi^2/2)\log(r_0/r)$. The cross term is
\[
 \frac1{2\pi}\int_{r<|z-x|<r_0}
 \nabla\big(\chi\log(1/|z-x|)\big)\cdot\nabla K\dd A
 =\chi(\bar K_r(x)-\bar K_{r_0}(x)).
\]
This follows by radial integration for smooth $K$ and the trace theorem on each fixed annulus for
$H^1$ functions. Both divergent terms cancel against \eqref{finitepart}, leaving only the regular
energy, the fixed-radius trace and a constant. At infinity write $Z=-4\log|z|+K$, with $K$ of
class $H^1$ in the reciprocal coordinate. The pure energy between $R_0$ and $R$ is $8\log(R/R_0)$
and the cross term is $-4(\bar K_R-\bar K_{R_0})$. Again \eqref{finitepart} cancels the moving
terms. In particular the finite parts are continuous in the regular parts in $H^1$.

The pulled fields have these local forms by ordinary conformality at the marked points and the
Laurent expansion at infinity. Away from them the Dirichlet norm of the composed regular part is
controlled by conformal invariance. More explicitly, for smooth differences $h$ on the sphere the
gradient of $h\circ f$ has $L^2$ norm bounded by the spherical Dirichlet norm of $h$. Its $L^2$
norm on a fixed compact subdisk is bounded by $C\norm h_{H^1(\SC)}$ by the change of variables
there. Poincar\'e with this subdisk as anchor bounds its full $H^1$ norm. The same argument
applies to $g$ after inversion. Density extends these bounds to every $h\in H^1(\SC)$, with the
composition identified locally. The functions $\log|f'|,\log|g'|$ have finite Dirichlet energy
\cite[Theorem~2.6]{vw}. The same anchor argument gives $H^1$ regularity in disk coordinates,
inverting the exterior coordinate for its norm. The smooth part of $P$ near the seam likewise
causes no singularity, by removing its local pole and infinity models before composition. These
facts justify the traces and continuity just used.

The area integrals are finite by \eqref{exp} in local charts and the strict pole bounds. At
infinity the factor $|z|^{-4}$ cancels the reciprocal Jacobian. The loop is chord-arc
\cite[\S2]{vw}, hence has zero planar area. The ordinary Jacobian therefore makes the area
integrals additive. For smooth $H$, both boundary integrals give $\int_\eta e^{Y/2}|dz|$ by the
arclength formula for rectifiable Jordan domains. Indeed the boundary parametrizations are
absolutely continuous and their speeds are $|f'|,|g'|$ almost everywhere, with the logarithms
given by their Sobolev traces \cite[\S2]{vw}. Approximation by smooth $H$ and \eqref{exp} for the
pulled traces give the common length in the general case.

\lead{Truncation and cutting.}
It remains to check the energy terms. First take $H$ smooth on the sphere. Replace each singular
logarithm by its value at radius $r_j$ inside that radius, and replace $-4\log|z|$ by $-4\log R$
beyond $R$, leaving $H$ unchanged. Call the resulting field $Y_{\mathbf r,R}$, with corresponding
pullbacks $U_{\mathbf r,R},V_{\mathbf r,R}$. It lies in the homogeneous Dirichlet space on the
plane. Write $D_B$ for the ordinary energy with coefficient $1/(4\pi)$. Theorem~3.6 of Viklund
and Wang \cite{vw} applied to $Y_{\mathbf r,R}/2$ gives
\begin{align}
 D_{\C}(Y_{\mathbf r,R})+\IL(\eta)
 =D_\D(U_{\mathbf r,R})+D_{\D^*}(V_{\mathbf r,R})
                 +2\m U-2\m V .\label{vw}
\end{align}
The traces are unchanged because all truncations are away from the seam.

The energy of the clipped field inside each small target hole is $O(r_j^2)$ and beyond $R$ is
$O(R^{-2})$, since the remaining smooth part has gradient $O(|z|^{-2})$ there. The analogous
errors on the two sources tend to zero as well. Indeed the log derivatives have bounded gradients
near the finite preimages and $\nabla\log|g'|=O(|z|^{-3})$ near infinity. Thus the energies in
\eqref{vw} equal the excised energies up to $o(1)$, using exact inverse images of the holes.
Passing from each inverse image to a round hole of radius $r_j/d_j$ changes the energy by
$O(r_j)$, since the symmetric difference has area $O(r_j^3)$ and energy density $O(r_j^{-2})$. At
infinity use $R/|a|$, with radial error $O(1)$ and density $O(R^{-2})$, for an error $O(1/R)$.

\lead{Transport of the circle terms.}
On the appropriate side, with $Z_j=U$ or $V$, smoothness of the regular parts gives
\[
 \overline{Z_j}_{r_j/d_j}(w_j)=\bar Y_{r_j}(p_j)+2\log d_j+o(1).
\]
The logarithmic counterterm changes by $(\chi_j^2/2)\log d_j$. In the exterior chart
\[
 4\bar V_{R/|a|}(0)+8\log(R/|a|)
     =4\bar Y_R(0)+8\log R+o(1),
\]
because the change $2\log|a|$ of the mean is multiplied by four. Adding the finite-part terms to
the excised identity now gives \eqref{globalid}. Finally take smooth $H_n\to H$ in $H^1(\SC)$.
The local cancellations and anchor estimates above make every finite part continuous, so this
passage requires no point values of an $H^1$ function.
\end{proof}

\subsection{Relation to the Disk Rate}
The action in \eqref{F} also allows singularities on $\T$. To see the sign of its linear term,
first take smooth $h$ and compare $Y=S+h$ to $S$. Use negative insertion terms with coefficients
$\chi_i$ in the bulk and $b_j/2$ on the boundary, evaluating each by the mean on the small circle
or its arc inside $\D$. In the difference the self-energies cancel. Equation~\eqref{green} gives
the cross term
\[
 \sum_i\chi_i h(z_i)+\tfrac12\sum_j b_jh(s_j)-\sigma\m h .
\]
The insertion differences cancel the evaluations, and the disk curvature term adds $2\m h$. The
result including the interactions is $\F(h)-\F(0)$. By \eqref{exp} and the strict pole bounds
this difference extends continuously to $H^1$. This explains the subtraction in \eqref{F} without
defining evaluation at a point of zero capacity.

The correction in \eqref{globalid} also agrees with the semiclassical limit of the conformal
weight. Indeed for $\Delta_\alpha=(\alpha/2)(Q-\alpha/2)$ in \cite[Theorem~3.5]{hrv} and
\cite[(1.20)]{lrvS}, one has
\[
 -2\ep\Delta_{\chi/\gamma}=\chi^2/2-2\chi-\ep\chi/2.
\]
Thus the coefficient itself is predicted by conformal covariance. The finite-part computation
establishes how it enters the cutting identity with a rough seam.

\begin{example}[A Dilation at a Pole]\label{dilation}
Take $\eta=\{|z|=a\}$ with $a>0$, $f(z)=g(z)=az$ and a single pole of order $\chi$ at zero. Both
chart derivatives are constant and the curvature terms cancel. The source inner radius for target
radius $r$ is $r/a$. The insertion changes by $-2\chi\log a$ and the inner counterterm by
$(\chi^2/2)\log a$. There is no remaining outer correction and the circle has zero Loewner
energy. In particular a correction linear in $\chi$ alone would fail already for circles of
radius different from one.
\end{example}

\section{What the Cut Determines}\label{limits}

\subsection{A Continuity Obstruction}
The finite-$\gamma$ identity in \eqref{ahs} is important even for a deterministic seam. The
topology for Theorem~\ref{tar} would make a direct contraction from a sphere field problematic.

\begin{proposition}[Restriction Across a Straight Seam]\label{restriction}
Restriction of smooth functions from the sphere to a hemisphere does not extend to a continuous
linear map from the dual of the full $H^1$ space to the corresponding dual on that hemisphere.
\end{proposition}
\begin{proof}
Use a local chart across the equator with coordinates $(x,y)$ in which the chosen side is $y>0$.
Take real smooth compactly supported $\psi,\rho$ with $\psi\ne0$ and $\rho(0)=1$. Set
\[
 h_\lambda(x,y)=\partial_y\big(\psi(x)\rho(y/\lambda)\big)
\]
and extend by zero within the chart margin. Integration by parts gives whole-sphere dual norm
$O(\sqrt\lambda)$, with the smooth metric density absorbed into the test. On the upper side test
against $\psi(x)\zeta(y)$, where $\zeta$ is smooth, compactly supported and one near zero. For
flat measure the result is $-\int\psi^2\dd x$ for small $\lambda$. A smooth positive density
gives the same nonzero limit weighted by its boundary value, by dominated convergence after
rescaling. Thus restriction is discontinuous even with the interface fixed.
\end{proof}

This example uses tests that see the boundary. Tests in the interior alone miss the effect.
Conversely the primitives $\psi(x)\rho(y/\lambda)$ tend to zero in $L^2$ while retaining a fixed
trace. The pair of length measures in Corollary~\ref{weldmap} carries information that cannot be
recovered continuously from general field data in $E$.

\subsection{A Loop Law Depends on Its Normalization}
Let $\J$ denote Jordan traces passing through $0$ and separating $-1$ from $1$, with spherical
Hausdorff distance. The pure energy $\IL$ fails to be a good rate on $\J$. Indeed each circle
$|z-a|=a$ for $a>1/2$ lies in $\J$ and has zero energy. As $a\downarrow1/2$ the unique Hausdorff
limit hits $1$ and leaves $\J$. The zero sublevel is therefore noncompact. This does not decide a
possible pair of bounds without goodness.

For the different normalization of Hughes \cite[Theorem~1.4]{hughes}, use loops through $1$
separating $0$ and $\infty$. With $f(0)=0$ and $g(\infty)=\infty$, the rate on the admissible
finite-energy traces is
\[
 \IL(\eta)+2\log\frac{|g'(\infty)|}{|f'(0)|},\qquad
 g'(\infty)=\lim_{z\to\infty}g(z)/z .
\]
For $|z-1/4|=3/4$, the exterior scale is $3/4$ and the conformal radius at zero is
$((3/4)^2-(1/4)^2)/(3/4)=2/3$. The cost is $2\log(9/8)$. The same circle lies in $1/4\le |z|\le2$
and has zero cost for the restricted loop measure of \cite[Theorem~3]{ft}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.43cm,y=1.43cm,font=\small,>=Stealth]
\begin{scope}[shift={(0,0)}]
\draw[steel!60] (-1.22,0)--(2.2,0);
\draw[sea,line width=1.1pt] (1,0) circle (1);
\draw[sea!65,line width=1pt] (.69,0) circle (.69);
\draw[brick,dashed,thick] (.5,0) circle (.5);
\foreach \p/\v in {-1/{-1},0/0,1/1}{\fill[ink] (\p,0) circle(1.45pt) node[below left=1pt] {$\v$};}
\node[ink] at (.49,-1.23) {\sffamily Rooted circles};
\end{scope}
\begin{scope}[shift={(5.05,0)}]
\draw[steel!60] (-1.15,0)--(1.29,0);
\draw[steel,dashed,thick] (0,0) circle (1);
\draw[sea,line width=1.15pt] (.25,0) circle (.75);
\fill[ink] (0,0) circle(1.45pt) node[below=2pt] {$0$};
\fill[ink] (1,0) circle(1.45pt) node[below right=1pt] {$1$};
\fill[brick] (.25,0) circle (1.45pt) node[above right] {$\frac14$};
\node[ink] at (0,-1.23) {\sffamily Shifted circle};
\end{scope}
\end{tikzpicture}

\caption{On the left the dashed limiting circle touches a separated point. On the right the
shifted circle and the dashed unit circle both pass through $1$. Their electrical thicknesses
differ.}
\end{figure}

In the unit-perimeter representation of \cite{ft} a combined area $S_0$ gives a power
$S_0^{4/\ep+1}$ under the three-area-mark normalization. In the disk--sphere--loop balance of
that paper, the term $-4\log S_0$ appears next to the two disk costs. For instance, normalize the
area-one round sphere to have equator of length one. Then $S_0=1/\pi$ and each disk has
$\psi(z)=-2\log(\pi(1+|z|^2))$,
with $D(\psi)=4\log2-2$. Its boundary density is $1/(2\pi)$, so
\[
 2I_\D(\psi)-4\log S_0=4\log(4\pi)-4 .
\]
This checks the additive constant in the normalization of \cite{ft}.

\subsection{A Complete Topology for Normalized Loops}
One can control both conformal maps by fixing three points on the loop.

Let $\mathcal C_{0,1,\infty}$ be the Jordan traces through $0,1,\infty$. Label the two components
so that the conformal maps from the upper and lower half-planes fix these three boundary points
in the indicated cyclic order. The Jordan extension theorem and the three normalizations give
unique maps $f_\pm$. Use the sum of the uniform spherical distances between corresponding maps on
the compactified closed half-planes. A Euclidean supremum would allow infinite distances. Indeed
the maps $z^\alpha$ above and $z^{2-\alpha}$ below, with arguments in $(0,\pi)$ and $(-\pi,0)$
before taking the powers and $0<\alpha<1$, map to complementary sectors and fix $0,1,\infty$.
Their distances from the identity are unbounded in Euclidean coordinates.

\begin{proposition}[Completeness]\label{metric}
The uniform spherical metric just defined on $\mathcal C_{0,1,\infty}$ is complete.
\end{proposition}
\begin{proof}
Identify each source with a closed disk. A Cauchy sequence gives two continuous uniform limits in
the sphere. Neither is constant by the three fixed values. On the interiors, local conformal
convergence and Hurwitz give univalence. Every compact subset of an interior image eventually
lies inside the corresponding approximating image, using local target charts and the argument
principle on small interior circles and a finite cover. Thus the two open images are disjoint.
The boundary images coincide as Hausdorff limits of the same curves, giving a compact set $K$.
Each equals the boundary of its open image by continuity on the closed disk and continuity of the
inverse in the interior.

If two distinct boundary points have the same value $p$, join them by a simple crosscut in the
source disk. Its image with $p$ is a Jordan loop, disjoint from the other open image, which lies
on one side. The crosscut's two source sides map to opposite sides, by local conformality along
its interior. The source boundary arc on the side away from the other open image must map to $p$
alone. Indeed its image lies in $K$, in the closure of both sides of the Jordan loop, and the
loop meets $K$ only at $p$. Constancy on an open arc contradicts Schwarz reflection in a local
chart. Thus both extensions are injective. Their common boundary is Jordan and the two normalized
maps realize the metric limit.
\end{proof}

Corollary~\ref{weldmap} controls the boundary matching at finite-rate limits. Control of the
uniformizing maps in this stronger metric would require a further argument.

\lead{Scope of the geometric statement.}
Theorems~\ref{one} and~\ref{two} prescribe the heavy marks in cut coordinates. For an
independently sampled sphere with fixed ambient heavy marks and a rooted loop, the preimages of
the marks would be random. An LDP in that setting remains a separate problem. A seam through a
charge also falls outside Theorem~\ref{classical}.

\clearpage\phantomsection\label{sec:references}
\end{document}